\documentclass[11pt]{article}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\definecolor{ink}{HTML}{145563}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Akram Younso (project director and contact)},pdftitle={A quadratic threshold for graceful leaf extensions}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\fl}[1]{\lfloor #1\rfloor}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A quadratic threshold for graceful\\[4pt] leaf extensions\par}
\medskip
Akram Younso\\
{\small Project director and contact person\\
\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}\quad $\cdot$ \quad 13 December 2026}
\end{center}
\begin{abstract}
For any tree of order $n$, attach new leaves at its vertices in arbitrary prescribed numbers. We prove that $2^{35}n^2$ final edges suffice for gracefulness. Two vertices with at least $16000n$ new leaves each suffice at any distance, irrespective of the other counts. A direct construction first gives a logarithmic loss. We remove it by grouping small subtrees and packing many transfers in parallel at hosts whose labels lie in a common residue interval.
\end{abstract}

\section{Results}
Let $H$ be a tree of order $n$. Write $a_v$ for the number of leaves attached to $v\in V(H)$, and $H(\mathbf a)$ for the resulting tree. Its edge count is $N=n-1+\sum_v a_v$. A graceful labeling is a bijection onto the integers $[0,N]$ whose absolute edge differences, called lengths, exhaust $[1,N]$. Intervals of ranks are integral. No labeling of $H$ is assumed.

\begin{theorem}\label{main}
For every $n\ge1$ and every $\mathbf a\in\mathbb Z_{\ge0}^{V(H)}$, the tree $H(\mathbf a)$ is graceful whenever
\[
 N\ \ge\ n^2\min\{2^{35},\,2^{25}\fl{\log_2(2n)}\}.
\]
\end{theorem}

\begin{theorem}\label{two}
If $a_u,a_v\ge16000n$ at any two distinct vertices $u,v$, then $H(\mathbf a)$ is graceful.
\end{theorem}

\begin{corollary}
A nongraceful tree with $N$ edges and $h$ internal vertices would have $h>\sqrt{2N}/2^{18}$. Its second largest number of pendant neighbors at an internal vertex would be less than $16000h$, padding the list with a zero if necessary.
\end{corollary}
\begin{proof}
Trees of order at most two are graceful. Otherwise the internal vertices induce a tree, and every remaining vertex is a leaf of that tree's extension. Apply both theorems.
\end{proof}

\paragraph{Context.}
Superdock \cite[Corollary 5.10]{superdock} obtained eventual gracefulness for attachment at one vertex. Lapierre and McGuinness \cite{lapierre} use bipartite graceful labelings with conditions on demands. The bound $3{,}955{,}201n^7$ in \cite{poly} applies to arbitrary demands. We retain those quantifiers. Its modular construction and the classical transfer of pairs are starting points here. Gemini 4 Neon \cite{neon} uses four connected anchors. The adjacent two-anchor result \cite{anchors} has a smaller linear constant and controls the extreme labels, but requires additional lower bounds off the edge. Theorem~\ref{two} permits arbitrary distance and zero demands elsewhere. We make no claim that the quadratic order is necessary. A zero threshold for all cores would settle the graceful tree conjecture.

The asymptotic manuscript \cite{large} concerns all sufficiently large trees and provides no numerical cutoff. Here every threshold is explicit. In particular the first theorem bounds the order of every possible exception in terms of its internal vertices alone. If $N\ge 2^{35}n^2$, some demand is positive and the argument constructs the required labeling without a search for a graceful labeling of the core.

\paragraph{Strategy.}
A partial tree rooted at zero is \emph{consistent} if its vertex labels are distinct nonnegative integers and its lengths are precisely the positive labels, each once. Every unused rank through $N$ may then be filled by a leaf at zero. In a signed version the nonzero absolute labels must be distinct and equal as a multiset to the lengths. A pair of new siblings at $p$ labeled $y,p-y$ has lengths $|p-y|,|y|$. A singleton at $p/2$ supplies its own absolute label.

Section~2 constructs signed labels and restores two sites. In the proof of Theorem~\ref{main} we first obtain a direct bound with a logarithm. This covers all smaller orders with better constants. The large-order construction then separates two costs. Long progressions are needed only along a tree of large subtrees and marked sites. In the remaining small subtrees it is the \emph{sum} of the low labels that could be too large. A simultaneous packing of transfers avoids paying that sum.

\section{Two sites at arbitrary distance}
\begin{lemma}\label{signed}
Every tree of order $s$ with a specified root admits a signed consistent labeling in $[-512s,512s]$ with the root at zero.
\end{lemma}
\begin{proof}
Put $G=256s$. Each freely generated label $z$ is a seed. Reserve $|z|,|z|/2,|z|/4$, even if fractional, disjointly across seeds. An actual halving uses its predecessor's reservation. Give the root children independent multiples of four in $[G,2G]$.

At a nonzero label $p$ consider only the unprocessed children. If their number is odd and a descending path of three edges remains, select such a path before making choices below it. Label its three new vertices
\[
                         y,\quad p-y,\quad p-2y.
\]
The three lengths are $|p-y|,|p-2y|,|y|$. Pair the other children. For an even number simply pair them. Both the triple and each pair use a fresh multiple of four $y$ in $[p/2-G/2,p/2+G/2]$. All outputs have modulus at most $2G$. Continue at every new vertex, omitting processed edges.

If an odd count occurs at remaining height at most two, use pairs and one singleton half. At the second level do the same, using a half only if needed. The starting label of this terminal procedure is divisible by four. A pair at a halved input has only terminal members. Thus all halves are integral, and each seed supports only a single chain of at most two halvings.

There are at least $64s$ choices in each interval. Each new seed excludes at most one trial by being zero. A comparison excludes at most ten trials, via ratios $\pm2^j$ with $-2\le j\le2$. Each equation is affine in $y$ and cannot be an identity, also between simultaneous outputs, because $p\ne0$ and their coefficient vectors in $(p,y)$ are nonproportional. At most three new seeds and at most $s-1$ seeds in all give fewer than $64s$ exclusions. The local multiset identities finish the proof.
\end{proof}

\begin{lemma}\label{interval}
Suppose a consistent partial tree with $j$ positive labels contains $0,P$ with $0<P\le N$. Remaining demands $a,c$ there satisfy
\[
 a\ge N-P+8B+10j+20,\qquad c\ge2B+4j+4,\qquad c\text{ even}.
\]
Each other remaining demand is even and is at a low site $0<p\le B$ or a high site $|p-P|\le B$, where $2B<P$. If the remaining demands sum to $N-j$, they can be filled.
\end{lemma}
\begin{proof}
Let $D_H,D_L$ be the high and low totals away from $0,P$ and put $D=D_H+D_L$. Index mirror pairs by $1\le x\le\fl{(P-1)/2}$, the pair being $\{x,P-x\}$. Reserve disjoint consecutive intervals of indices of sizes
\[
                  D_H/2+2B+j+2,\qquad D_L/2+B+2j+2.
\]
They fit since $P-D=a+c+j-(N-P)$ gives $P-2\ge D+6B+6j+8$.

In the first interval scan $x$ upwards starting $B$ positions into the interval. Process high parents $P+d$ by nonincreasing $d$. Set $y=x-d$ and use $x,P-y$ if free. Their sum is $P+d$. Both $x,y$ increase strictly throughout the scan, so previous successes cannot interfere and at most $j$ trials fail. The two margins of width $B$ keep both indices inside.

In the second interval provisionally place every intact mirror pair at $P$. Again scan from $B$ positions in, processing low sites $p$ in decreasing order, with $y=x-p$. Require both pair indices intact at the start of this scan. Transfer $x,P-y$ to $p$, exchanging lengths $P-x,y$. The strict increase of both indices prevents reuse of a slot even if an index occurs on both sides. Each spoiled index costs at most two trials, giving at most $2j$ failures. At most $2B+4j+4$ provisional leaves remain at $P$, an even number.

Outside the intervals at least $P-2-D-6B-8j-8\ge c$ slots remain in intact pairs. Use whole pairs for the remaining demand at $P$ and fill unused labels at zero. The number of these labels is $a$ by subtraction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two}]
Incorporate one leaf at each other odd site and two at each other positive even site. The prepared order $s$ is at most $3n$ and residual demands elsewhere are even. Put $B=512s$, and let $P$ be the largest even integer at most $N-B$. Then $B\le N-P\le B+1$ and $P>4B$.

We place $u,v$ at $0,P$ except in one elementary case. Treat them as a common zero modulo $P$. Use Lemma~\ref{signed} on the following reduced trees. Ordinary nonzero signed labels $p$ are represented by $p$ for $p>0$ and $P+p$ otherwise. A magnitude $d$ indexes the two ranks $d,P-d$. The signed spectrum gives one label and one length per class modulo sign and $P$, subject to the specified restorations.
\begin{enumerate}
\item For adjacent sites contract $uv$ to the root, then restore length $P$.
\item At distance at least three write the path $u,w,z,\ldots,v$. Delete $uw$, contract $wz$ to a tag and identify $u,v$ as root. The deletion separates the two sites, so this gives a tree. Negate the signed solution if necessary so the tag has label $t>0$. Put $z=t,w=P+t$. The restored edges $uw,wz$ supply $P+t,P$.
\item At distance two write $u,w,v$. If $w$ has a third neighbor $x$, put $(u,w,v,x)=(0,P+t,P,t)$. If $w$ is bare but there is a path $u,x,y$ off the main path, interchanging the sites if necessary, put
\[
                 (u,w,v,x,y)=(0,P-t,P,P+t,t).
\]
In each case replace the displayed connected subtree by an edge from the root to a tag, reattaching outside components at the root for $u,v$ and at the tag otherwise. Use the positive tag value $t$ as above. In the arm case $w$ has no outside edges, so all ordinary attachments at the tag have residue $t$. The special lengths are respectively $P+t,t,P$ and $P-t,t,P+t,P$. In the first case add $P-t$ at zero. The second case already fills the tag class.
\item Otherwise the prepared tree is a two-edge path with leaves at its ends. Preparation ensures the same description of the final tree. For total leaf counts $a,c$ at the ends, use $0,1$ at the ends, $c+2$ at the middle, $2,\ldots,c+1$ at the leaves of $1$ and $c+3,\ldots,N$ at zero. These lengths exhaust $1,\ldots,N$.
\end{enumerate}

In the first three cases the only possible excess ordinary length is $P+d$, $0<d<t$, from a neighbor of $P+t$. Place a leaf at $P$ with label $P+d$ to supply $d$. This slot is free since the only exceptional label above $P$ is $P+t$, and the affected classes are distinct. Each ordinary class now has one rank and one in-range length. Give its unused rank to a leaf at zero or $P$, whichever supplies the missing length. Use the free midpoint $P/2$ at $P$ if needed to leave even demand there. No original magnitude meets the midpoint. The corrections use at most $2s+1$ leaves, giving $j\le3s$ positive labels. Both demand margins of Lemma~\ref{interval} follow from $s\le3n$, in particular $9B+10j+21+2s+1\le16000n$. All remaining sites are in the stated ranges. Apply the lemma.
\end{proof}

\section{Positive labels and transfer runs}\label{positive}
By Theorem~\ref{two} it remains to consider at most one demand at least $16000n$. The case $n=1$ is a star, so take $n\ge2$. Let $u$ maximize the demand. Incorporate one leaf at each odd site other than $u$, obtaining a tree of order $s\le2n$ rooted at $u$. Demands away from $u$ are now $2d_i$, with $0\le d_i\le8000n$. We call two leaves a unit. Put $L=\fl{\log_2(2n)}$, so $2^{L-1}\le n<2^L$ and $L\le n$.

\paragraph{A fan.}
At a labeled vertex $p>0$, let $x$ be a child with a nonleaf child. Select $r\ge1$ children of $x$ with a nonleaf last and choose one child of the last. Give $x$ label $t$, the selected children labels
\[
             p-t,\ p-2t,\ \ldots,\ p-rt,
\]
and the chosen next vertex label $p-(r+1)t$, all positive. The edge into $x$ supplies $p-t$, the edges from $x$ supply $p-2t,\ldots,p-(r+1)t$, and the final edge supplies $t$. Remaining children at $t$, if any, will be paired. Continue on unprocessed edges at all new vertices.

\paragraph{Reservations.}
A free output is a seed. Reserve $z,z/2,\ldots,z/2^h$ for each seed $z$ with $h=3$ or $4$ as specified below. Require reservations of distinct seeds disjoint. Only an actual singleton half may use its predecessor's reservation. Each vertex produces at most one singleton. Each comparison between two seeds excludes at most $2h+1$ parameter values, since the free outputs of a pair or fan are nonconstant affine expressions and no two simultaneous expressions are proportional as forms in the parameter and $p$. All comparisons count only positive trials. There are fewer than $2n$ seeds overall.

\begin{lemma}\label{primes}
There are more than $200n$ primes in $(500n,2^{12}nL]$.
\end{lemma}
\begin{proof}
Put $U=2^{12}nL$. The exponent of a prime in $\binom{U}{U/2}$ is a sum of floor differences, each zero or one, over its powers up to $U$. Its prime part is at most $U$. The central coefficient is at least $2^U/(U+1)$. Thus the number of primes through $U$ is at least
\[
 (U-\log_2(U+1))/\log_2 U\ \ge\ .9U/(8L)>460n ,
\]
using $\log_2 U<12+L+\log_2 L\le8L$ and $\log_2(U+1)\le U/10$ for $U\ge2^{14}$. At most $250n+1$ primes are at most $500n$, by parity.
\end{proof}

\paragraph{The collision test for long fans.}
If the step $t$ is divisible by a candidate prime and $p-it$ conflicts with an old seed $z$, then
\begin{equation}\label{prime}
               2^a p-2^b z=2^a i t,\qquad
               0\le a,b\le h,\quad \min(a,b)=0 .
\end{equation}
For each ratio the left side is fixed, nonzero in a collision, and divisible by that prime. This bounds exclusions for \emph{all} indices $i$ together. We will also exclude conflicts of $t$ itself and verify separation inside the fan.

\begin{lemma}[Transfer run]\label{run}
Let a high parent $P$ have one available unit. For a list of low parents of ranks $t_1,\ldots,t_k$, repetitions allowed with enough units, take $x_i=x_{i-1}+t_i$ with $0<x_0\le x_k<P/2$. Suppose the ranks $x_i,P-x_i$ are free. One unit can be placed at each listed occurrence and one at $P$, using exactly those ranks as both labels and lengths.
\end{lemma}
\begin{proof}
At $t_i$ place $x_i,P-x_{i-1}$. These give lengths $x_{i-1},P-x_i$. Close at $P$ with $x_0,P-x_k$, giving lengths $P-x_0,x_k$. The two lists telescope. All ranks are distinct by strict increase and separation of the two halves.
\end{proof}

\paragraph{Layers and final pairs.}
For a high parent with at least $\max d_i$ units over some low sites, order these sites by nonincreasing $d_i$. In layer $j$ list the initial segment with $d_i\ge j$. Start each run at $X+j$. All coordinates are distinct when every low rank exceeds $8000n$, since they are translates of the same prefix sums by shifts in $[1,8000n]$. Reflections at the common parent are distinct too.

After all low demands are filled, any remaining high parent $p$ may take pairs $x,p-x$ of unused ranks. The $\fl{(p-1)/2}$ candidate pairs are disjoint. At most $2n+16000n^2$ positive labels are used before filling at zero, counting all prepared vertices and all demands off $u$. We always have more candidate pairs than this. Since each pair preserves consistency, the unused ranks through $N$ give exactly the outstanding leaves at zero by subtraction.

\section{The direct construction}
We first prove sufficiency of $2^{25}n^2L$. Mark a site $v\ne u$ maximizing the positive residual demand off $u$ if any. Set
\[
                  B=2^{16}nL,\qquad R=480nB .
\]
Use reservation depth three. Give every root child a free multiple of 16 in $[R,R+B]$. At a high input $p$ apply a fan to each unmarked child having a grandchild, selecting \emph{all} its children. Use $t=16q$ with $q$ from Lemma~\ref{primes}. The label $t$ is low, every other output high. Recurse on the high outputs. Pair all other children at $p$ with a fresh multiple of 16 in $[p/2-B/2,p/2+B/2]$ and its complement, allowing one singleton half. Recurse normally at the mark. Every other child in this last pool has at most leaf children, handled by the same pairing and halving rule. A mark reached as a leaf child is high as well.

Along a route the scale can halve once to continue at the mark and twice in a terminal group. Pair complements can lose divisibility only to the extent already lost in their input. All halves are integral. The successive fan subtractions on a route cost at most $2nB$, since the index $i$ of each selected output is bounded by the number of fresh high vertices in that fan. Initial and division errors cost at most $3B$. Hence, including during trials, each high label lies within
\[
      (2n+3)B\le R/128
\]
of one of $A=R,R/2,R/4,R/8$. Thus it belongs to $[15A/16,17A/16]$, and no label exceeds $R+B$ since fans decrease labels and paired outputs stay below their input. All low labels are in $(8000n,B]$.

Free pairs and root choices have at least $B/16$ trials, more than the comparison count. In a fan the high outputs decrease strictly in one band of ratio below two and exceed $8B$. In \eqref{prime} the left side has modulus at most $16R\le2^{31}n^3<(500n)^4$. Thus at most three primes per ratio can cause a high collision with one old seed. With seven further exclusions for the low label this costs at most 28 primes per old seed. Lemma~\ref{primes} suffices.

If any low demands remain, use the layers at the marked rank $P$, with $X=\fl{P/6}$. The sum of the low steps in a layer is at most $nB$ as only original sites have demands. Since $P\ge15R/128$, all coordinates satisfy $P/6<x<P/5$. For $P$ at scale $A$ this gives
\[
 5A/32<x<17A/80,\qquad 3A/4<P-x<85A/96.
\]
The first interval lies between the bands at $A/8$ and $A/4$, the second between those at $A/2$ and $A$. Both exceed $B$ even if some smaller bands are absent. Thus the runs fit. The smallest high rank is at least $15R/128$, sufficient for the final pairs. Since $R+B\le2^{25}n^2L$, this proves the direct bound.

\section{Grouping small subtrees}
It remains to prove the absolute quadratic bound when $L\ge1025$. Indeed the direct bound already suffices when $L\le1024$. For $L\ge1025$ we repeatedly use
\begin{equation}\label{gap}
                   n\ge2^{L-1}\ge2^{50}L^{24}.
\end{equation}
The second inequality holds at $1025$ and persists since $(1025/1024)^{24}<2$. This large cutoff lets us state all estimates with integer constants.

Set
\[
 B=2^{18},\qquad F=Bn,\qquad W=2^{27}n^2,\qquad R=192W .
\]
Here $B$ is a constant. Call a prepared vertex large if its rooted subtree has more than $L$ vertices. Group maximal remaining subtrees, without splitting any, ending a group when its total size first reaches $L$. There are at most $2n/L+1$ groups of size at most $2L$. In each group mark one site maximizing positive residual demand, if present. Separately mark one maximizer among large vertices other than $u$ with positive demand, if present. A descending path meets at most two marks.

We use reservation depth four and multiples of 16 for all free parameters. A direct parameter interval of length at least $F/30$ has at least $\fl{F/(30\cdot16)}>288n$ trials. This suffices even for 16 new seeds, since each has fewer than $2n$ comparisons of nine ratios including the other new seeds counted in sequence.

\begin{lemma}[Local construction]\label{local}
Consider an input $p$ divisible by 16 with an unprocessed rooted subtree of order $m$ including that input. If $p\ge Fm$, it can be finished below $p$ while respecting old reservations, with all new labels greater than $8000n$. The input is a fresh seed. This construction is used only in subtrees without marks.
\end{lemma}
\begin{proof}
At remaining height at most two choose pairs in the middle third of each input and at most one singleton half per vertex. Labels are at least $F/9$ and the shortest pair interval has length at least $F/9$. Only these last two levels can lose powers of two.

At greater height, pair child subtrees of sizes $a,b$ by choosing $y\ge Fa$, $p-y\ge Fb$ and recursing. The interval has length at least $F$. With odd child count first leave out one child $x$ having a grandchild. Write its child subtree sizes $b_1\ge\cdots\ge b_k$, where $b_1\ge2$. Put $U=\sum_{i=2}^k b_i$, $b_{k+1}=0$. There is an $r$ of the parity of $k$ satisfying
\[
       1\le r\le\min(k,14),\qquad 2(r+1)b_{r+1}\le U .
\]
For $k\le14$ take $r=k$. Otherwise, for even $k$, failure would give $b_r+b_{r+1}>U/(r+1)$ for $r=2,4,\ldots,14$, contradicting $\sum_{j=1}^7 1/(2j+1)>1$. For odd $k$ use $b_2>U/4$ and the pairs for $r=3,5,\ldots,13$, since $1/4+\sum_{j=2}^7 1/(2j)>1$.

Use the first $r$ subtrees in a fan with the largest last. Choose a multiple of 16 satisfying
\[
 2b_{r+1}+\frac1{2(r+1)}\ \le\ \frac{t}{F}\
                    \le\ 2b_{r+1}+\frac1{r+1}.
\]
There are at most 16 new seeds, the interval has length at least $F/30$, and $t\ge F/30>8000n$. The subtraction $(r+1)t$ is at most $(U+1)F$. Thus every selected output other than $t$ has at least $Fb_1$, sufficient for its remaining subtree, including the chosen child inside the largest subtree. These remaining subtrees are disjoint. Pair the unselected children at $t$ by size as above. Each pair has total size at most $2b_{r+1}$, leaving at least $F/30$ slack. All recursive inputs are multiples of 16. Induction on the remaining size proves the lemma.
\end{proof}

\section{Keeping the high labels on a quadratic scale}
Give root children free multiples of 16 in $[R,R+F]$. At a high input $p$ use a fan for each unmarked child $x$ having a grandchild. Select all children of $x$ that are large or have a mark in their rooted subtree. Add a nonleaf child if needed, and one more child if necessary to leave an even number unselected. Put a selected nonleaf last. Let $r$ be the selected count and $m\le L$ the largest unselected subtree size, or zero. Choose
\begin{equation}\label{steps}
           (2m+1)F\le t\le(2m+1+\min(r,L))F .
\end{equation}
Pair the unselected children at $t$ by size as in Lemma~\ref{local} and use that lemma at their inputs. Recurse at the $r+1$ high outputs on remaining edges. All large vertices given low ranks are therefore steps $t$ of high-input fans.

Pair the other children of $p$ with a multiple of 16 within $F/2$ of $p/2$ and its complement, with at most one singleton half. Continue at marks, treating unmarked members of this pool as in the direct construction. There are at most two scale divisions through marks and two final divisions on a descending route. Hence all divisions are integral, even when a complement inherits a reduced power of two. The step $t$ is a fresh multiple of 16, so both parts of every unselected pair at $t$ are multiples of 16 when the first is chosen so. Each starts a separate local construction. Every mark is high.

\paragraph{Bounds before choosing the steps.}
Over all high-input fans, the sum of $m$ is at most $2n$, since unselected subtrees exit the high construction permanently. The sums of $r$ and of 1 are each at most $2n$ by counting new vertices. Thus
\begin{equation}\label{mass}
             \sum t\le 8Bn^2,\qquad t\le4FL .
\end{equation}
Local ranks are smaller than their initiating step. Along any high route the fans with $r\le5$ cost at most $6\sum t\le48Bn^2$ in subtractions. For $r\ge6$, at least $r-2$ children were mandatory and at most one continues the route. The remaining $r-3$ or more mandatory subtrees are disjoint over these fans. Each contains either more than $L$ vertices or a mark. There are at most $2n/L$ disjoint subtrees of the former kind and at most $2n/L+2$ marks. Thus their total number is at most $5n/L$. Since $r+1\le3(r-3)$, these fans cost at most $3(5n/L)4FL=60Bn^2$. Including the initial error and the errors at divisions, at most $5F$, we get
\begin{equation}\label{high}
     |p-A|\le128Bn^2=W/4,\qquad
     A\in\{R,R/2,R/4,R/8,R/16\}.
\end{equation}
These arguments also apply to any partial route and candidate satisfying \eqref{steps}. In particular all high outputs are positive, exceed $16\cdot4FL$ by \eqref{gap}, and within one fan are strictly decreasing in a band of ratio below two.

\paragraph{Existence of steps.}
When $r\le L$ the interval in \eqref{steps} has length $rF$. At most $18n(r+2)$ trial values are lost by seed comparisons, fewer than the multiples of 16 available. For $r>L$ take the least multiple of $16q$ meeting the lower bound for each prime $q$ of Lemma~\ref{primes}. The overshoot is at most $16q\le FL$. Candidates are distinct since any product of two such primes exceeds $4FL$ by \eqref{gap}. In \eqref{prime} the left side has modulus below $2^{42}n^2<(500n)^3$, by \eqref{high} and \eqref{gap}. At most two candidate primes per ratio can cause a high collision with each old seed. Including the step itself, at most $27$ candidates per old seed are forbidden. The prime supply suffices. Root and pair choices use the earlier interval bound.

\section{Packing the transfers}
We now use the high marks to supply the closing units of Lemma~\ref{run}. Coordinates $x$ for large low vertices will be in $[W,2W]$, and those for small low vertices in $[4W,5W]$. All prepared low labels exceed $8000n$ and are at most $4FL<W$. All high labels are within $W/4$ of their scales, the smallest scale being $12W$. Thus the reflections $P-x$ are above $5W$, strictly below their own band and strictly above the next smaller band. Reflections from different bands cannot meet. Within one band the two coordinate intervals give disjoint reflected intervals since host variation is at most $W/2$.

For the large low vertices take the large mark as host and use layers with $X=W$. They fit by \eqref{mass} and the $8000n$ layer bound. The mark has sufficient demand by maximality. Skip any empty allocation. Write $D$ for the sum of $d_i$ over the small low sites. Always $D\le8000n^2$.

\subsection{Sparse case}
If $D\le n^2/L$, use layers separately in each small group at its own mark, choosing each run's start freely in $[4W,4W+W/2]$. There are at most $2L$ steps per run, so its span is at most $8BnL^2<W/2$ by \eqref{gap}. Previous small runs have used at most $4D$ positions. Each of at most $4L+2$ current positions excludes at most one start per previous position, so at most $24LD\le24n^2$ starts are forbidden. Thus a start always exists.

\subsection{Dense case}
Suppose $D>n^2/L$. Each group has at most $2L$ vertices. Its mark can supply at least the group's low demand in units divided by $2L$. Choose a single high band whose marks have total capacity at least
\[
                        D/(10L)>n^2/(10L^2).
\]
Since a closing unit can come from any high host, we can pool this capacity. Units left unused at a mark will still be placed there as ordinary pairs.

Set $K=L^6$ and $w=\fl{n/L^{14}}$. Partition the multiset of steps, with $d_i$ copies of rank $t_i$, into intervals $[T,T+w)$ beginning at $8000n$. By \eqref{gap}, $w\ge n/(2L^{14})$, so there are at most $9BL^{15}$ intervals and $T\le4BnL$ for any occupied interval. In each put $q=\fl{T/16}$ and form batches of $Kq$ steps, setting aside the remainder. The total set aside is at most
\[
               9BL^{15} K\,(4BnL/16) \le 3B^2 n L^{22}.
\]
Full batches use $q$ closing units apiece, at most $D/K$ altogether.

\paragraph{Finding the hosts.}
Stop using a mark for batches as soon as its available units fall below $n/L^3$. Such discards cost at most $n^2/L^3$ units. Let $P_0$ be the greatest available rank. Inspect available marks in $[P_0-KT,P_0]$, dividing them by least nonnegative residues modulo $T$ into four consecutive quarter intervals. If no quarter has $q$ units, discard this window for batch purposes and retry. Each such failure costs less than $4q\le T/4$ units and, if marks remain, lowers the maximum by at least $KT$. The total drop across the band is at most $W/2$. Allowing a possible last failure, the losses are at most $W/(2K)+BnL$.

The following table bounds every cost in units of $n^2/L^2$, by \eqref{gap} and $L\ge1025$.
\[
\begin{array}{lcc}
 \text{Cost} &\text{Scaled upper bound}&\text{At most}\\ \hline
 \text{Small remainders at marks}&1/L&1/1024\\
 \text{Failed windows, excluding last}&2^{26}/L^4&1/4096\\
 \text{Last failure}& B L^3/n&1/1024\\
 \text{Full batches}&8000/L^4&1/1024\\
 \text{Set-aside steps}&3B^2L^{24}/n&3/1024
\end{array}
\]
Their sum is below $1/10$, so the supply cannot run out. In a successful quarter take $q$ units, exhausting each chosen host except possibly the last. At most $1+qL^3/n$ hosts are needed. Order the $q$ columns by nonincreasing host residue, keeping each host in one block. Write $P_j$ for the host of column $j$.

\paragraph{Coordinates within a batch.}
Start column $j$ at $a+b_j$, where $b_1=0$ and successive gaps are one within a host block and $1+Kw$ between blocks. Then
\[
 \max_j b_j+Kw\le q+(1+qL^3/n)Kw<T/4 .
\]
Indeed $q\le T/16$ and $Kw\le n/L^8$ with $T\ge8000n$. Split the $Kq$ steps into $K$ rows of $q$ steps, sorting each row in nondecreasing order. Each column gives one run. Its coordinates, including row zero, are
\[
 x_{ij}=a+iT+b_j+e_{ij},\quad 0\le e_{ij}\le Kw.
\]
Rows are separated and each row increases strictly since the partial excesses $e_{ij}$ are nondecreasing across columns. Reflections at the same host are therefore distinct. For different host blocks consider the signed representatives
\[
                    (P_j\bmod T)-b_j-e_{ij}.
\]
They strictly decrease from any earlier block to any later block even at different rows, since the boundary spacing exceeds $Kw$. They lie in an interval of width less than $T/2$. Thus they are distinct modulo $T$, so no two such reflections coincide.

\paragraph{Between batches.}
Start at $a=4W$ and advance $a$ by $3KT$ after each successful batch. Its coordinates are at most $a+KT+T/4$. Its smallest reflection is at least $P_0-a-2KT-T/4$, while later reflections are at most $P_0-a-3KT$ since the maximum never increases. Both kinds of ranks stay disjoint. Total advance is at most $96D<W/2$, using $q\ge T/32$. For each set-aside step take any remaining closing unit and translate a one-step run in the sparse start interval. At most $16D<W/2$ starts are forbidden and the step is at most $4FL<W/2$. This finishes the packing.

\paragraph{Conclusion.}
Every low demand has been met. Each remaining high parent has rank at least $12W-W/4$, so the final pair procedure of Section~\ref{positive} applies. The largest required label is at most $R+W/4<2^{35}n^2$. Filling at zero proves Theorem~\ref{main}. \hfill$\square$

\paragraph{Scope of the checks.}
The accompanying arithmetic script checks the parameter margins at the ends of the direct regime and the transition to the large-order estimates. It also checks the fan-width inequalities and tests the integer transfer identities. These are local checks. The universal bounds rely on the proofs above.

\paragraph{Contributions and research support.}
Akram Younso directed the project and serves as contact. AI agents developed the proofs, drafted the paper and performed the checks. This paper isolates the explicit quadratic argument from a longer working manuscript and reduces its constants by a factor of four. No human verification or full formal proof is claimed. We welcome model access and computing support from AI laboratories for formal verification and improvements to the bounds.
\end{document}